\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Balanced Merkle Inclusion in Lean 4:\\
Logarithmic Depth and Path Bounds, Inclusion Soundness,\\
and Tamper Rejection Under an Abstract Injective Hash Interface}
\author{Ryan Williams\\
Sovereign Mohawk Proto LLC, Seattle, Washington, USA\\
ORCID: 0009-0005-1126-7004\\
Email: \texttt{r.williamspbg@gmail.com}\\
GitHub: \texttt{rwilliamspbg-ops}}
\date{5 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We formalize a balanced Merkle tree in Lean~4 and prove its structural
guarantees with explicit claim boundaries. For a log $xs$ of $n$ leaves,
the largest-power-of-two split construction \texttt{treeBal} has depth at
most $\lfloor\log_2 n\rfloor+2$ (\texttt{treeBal\_depth}), every inclusion
path has length at most $\lfloor\log_2 n\rfloor+2$
(\texttt{treeBal\_pathLen\_bound}), and its leaves are exactly $xs$ in order
(\texttt{treeBal\_leaves}). Under an abstract \texttt{HashFn} interface
carrying injectivity of the serialized-input hash and of the leaf hash as
structure fields, a path reconstructing the root names a member of the log
(\texttt{treeBal\_inclusion\_sound\_log}); non-members, tampered leaves, and
tampered siblings are rejected
(\texttt{treeBal\_nonmember\_rejected},
\texttt{treeBal\_tampered\_leaf\_rejected},
\texttt{treeBal\_tampered\_sibling\_rejected}). Append-stability is proved
only at the power-of-two boundary
(\texttt{treeBal\_append\_of\_pow2\_left}); strong prefix-stability at other
lengths is false for a length-dependent split and is not claimed. The
injectivity hypotheses are uninstantiable for any finite digest type by
pigeonhole, so these are conditional structural theorems, not hash
security: we claim no collision resistance, second-preimage resistance, or
security of SHA-256 or any concrete hash, and no deployed-system claim.
\end{abstract}

\section{Introduction}
Merkle inclusion proofs are usually presented as obviously sound given a
collision-resistant hash. This note makes the conditional structure exact
in Lean~4: which hypotheses are consumed, what depth and path bounds the
balanced construction actually gives, where append-stability holds and
where it fails, and why the hypothesis as formalized cannot be discharged
by a finite digest. The value is the audit trail, not novelty of the
construction.

Sources are at Sovereign-Mohawk-Proto commit
\texttt{c58e95932e35a342fc7322ab1f63495ca1340fbf}:
\texttt{Anchor/Primitives.lean}, \texttt{Anchor/Merkle.lean}, and
\texttt{Anchor/MerkleBalanced.lean} (52 theorem/lemma declarations across
the latter two), reproduced in \texttt{anc/}. No \texttt{sorry},
\texttt{admit}, declared axiom, or \texttt{native\_decide} occurs in these
modules; compilation rests on the repository CI formal-proof gate and was
not re-run for this packet.

\section{The abstract hash interface}
\texttt{DigestInput} has three constructors---empty, leaf digest, and node
over two digests---distinct by construction, giving domain separation at
the type level. \texttt{HashFn leaf Digest} bundles
\texttt{leafHash : leaf $\to$ Digest},
\texttt{hash : DigestInput Digest $\to$ Digest}, and two fields:
\texttt{hashInjective : Function.Injective hash} and
\texttt{leafHashInjective : Function.Injective leafHash}. They are explicit
hypotheses carried by the structure, not global axioms.

\paragraph{Uninstantiability caveat (prose, not a Lean theorem).}
If \texttt{Digest} is finite and nonempty, no \texttt{HashFn} exists:
\texttt{DigestInput Digest} strictly contains a copy of
$\mathrm{Digest}\times\mathrm{Digest}$, so an injective
\texttt{hash} into \texttt{Digest} contradicts pigeonhole. Every soundness
theorem below is therefore conditional on an ideal-hash hypothesis that
real finite digests only approximate computationally. This is stated, not
hidden: the theorems characterize what perfect injectivity would buy.

\section{Balanced construction and bounds}
\texttt{balSplit n = 2\^{}(n-1).log2} splits a list of length $n\ge2$ at
the largest power of two below $n$; \texttt{treeBal} recurses on the two
parts. The append-stable alternative in \texttt{Merkle.lean}
(\texttt{treeOf}) attaches each new leaf as a right child, giving root
extension/monotonicity (\texttt{anchor\_monotonicity}) at $O(n)$ path
cost. The balanced construction trades that for logarithmic paths.

\begin{theorem}[\texttt{treeBal\_depth}, \texttt{treeBal\_pathLen\_bound}]
$\mathrm{merkleDepth}(\mathrm{treeBal}\ xs)\le |xs|.\mathrm{log2}+2$, and
any path validating in \texttt{treeBal xs} has
$\mathrm{pathLen}\ p\le |xs|.\mathrm{log2}+2$, where \texttt{pathLen}
counts the leaf node plus one per upward step.
\end{theorem}

\begin{theorem}[\texttt{treeBal\_leaves}]
$\mathrm{MerkleTree.leaves}(\mathrm{treeBal}\ xs)=xs$: no leaf is dropped,
duplicated, or reordered.
\end{theorem}

\begin{theorem}[\texttt{treeBal\_append\_of\_pow2\_left}]
If $|xs|=2^k$, $k\ge1$, $0<|ys|<|xs|$, then
$\mathrm{treeBal}(xs{++}ys)=\mathrm{node}(\mathrm{treeBal}\ xs)
(\mathrm{treeBal}\ ys)$: the old tree is exactly the left child. At
non-power-of-two lengths the split point moves when $n$ increments, so
strong prefix-stability fails; it is not claimed.
\end{theorem}

\section{Inclusion soundness and negative controls}
A \texttt{MerklePath} is a bottom leaf with a list of directed sibling
steps; \texttt{reconstruct} folds it to a root digest.

\begin{theorem}[\texttt{treeBal\_inclusion\_sound\_log}]
Given \texttt{h : HashFn leaf Digest}, if a path with bottom $l$
reconstructs $\mathrm{merkleRoot}\ h\ (\mathrm{treeBal}\ xs)$, then
$l\in xs$.
\end{theorem}

The proof descends the tree using \texttt{hashInjective} to force
constructor agreement at each node and \texttt{leafHashInjective} at the
leaf (\texttt{merkle\_inclusion\_sound}). Corollaries are the negative
controls an auditor asks for: a non-member cannot verify under any path
(\texttt{treeBal\_nonmember\_rejected}); changing the bottom leaf changes
the reconstructed root (\texttt{treeBal\_tampered\_leaf\_rejected});
replacing a sibling digest changes it too
(\texttt{treeBal\_tampered\_sibling\_rejected}, via
\texttt{reconstruct\_up\_injective}).

\section{Claim boundary}
Claimed: the depth/path bounds, leaf preservation, boundary
append-stability, and conditional inclusion soundness above, as Lean~4
theorems about the abstract model. Not claimed: collision or
second-preimage resistance of any concrete hash (the injectivity
hypothesis is uninstantiable for finite digests, \S2); security of
SHA-256; correspondence to any Go/Rust implementation; network,
anchoring-service, or production readiness; append-stability away from
power-of-two boundaries. Hexagon deposits are not peer-reviewed.

\end{document}